\documentclass[11pt]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb}
\usepackage{array}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{listings}
\usepackage[obeyspaces,spaces]{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareUrlCommand\file{\urlstyle{tt}}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\newcommand{\Useven}{U_7}

\lstdefinelanguage{lean}{
  morekeywords={theorem,def,structure,where,noncomputable,Prop,Type,by,fun,sorry},
  sensitive=true,
  morecomment=[l]{--},
  morecomment=[s]{/-}{-/},
}
\begin{document}

\title[The Erd\H{o}s--Gy\'arf\'as conjecture for cubic planar graphs]{A formal proof of the
Erd\H{o}s--Gy\'arf\'as conjecture for cubic planar graphs}

\author{Janis Klaise}

\date{17 December 2026}


\begin{abstract}
The Erd\H{o}s--Gy\'arf\'as conjecture (Erd\H{o}s Problem~64) states that every graph with minimum
degree at least~$3$ has a cycle whose length is a power of~$2$. Heckman and Krakovski proved it for
$3$-connected cubic planar graphs, with a cycle of length $2^k$ for some $2\le k\le 7$. We describe a
formal proof, in Lean~4 with Mathlib, that every finite nonempty cubic planar graph has a cycle of
length $2^k$ for some $k\ge 2$. The proof formalizes the discharging method of Heckman and Krakovski
for an abstract interface that also covers graphs that are not $3$-connected. At faces of length~$17$
the printed argument does not close, in our reading; we close this case with computer-generated
certificates that the Lean kernel checks. Some other steps of the printed argument are incomplete as
printed, and the formal proof takes other routes there. Graphs that are not $3$-edge-connected are reduced to the
$3$-edge-connected case by a decomposition and a construction that we call the necklace. The
development also proves the theorem of Heckman and Krakovski in their form. The proof depends only
on the three standard axioms of Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The Erd\H{o}s--Gy\'arf\'as conjecture states that every finite simple graph with minimum degree at
least~$3$ has a cycle whose length is a power of~$2$~\cite{Erd97}. It is Problem~64 of the online
collection of Erd\H{o}s problems~\cite{EP64}. A simple graph has no cycle of length $1$ or~$2$, so
the conjecture asks for a cycle of length $2^k$ with $k\ge 2$. Erd\H{o}s and Gy\'arf\'as believed
that the answer is negative~\cite{EP64}, but Liu and Montgomery proved that every graph whose minimum
degree is larger than some absolute constant has such a cycle~\cite{LM23}. For small minimum degree,
in particular for minimum degree~$3$, the conjecture is open.

For cubic planar graphs, Heckman and Krakovski proved the following theorem.

\begin{theorem}[Heckman--Krakovski~{\cite[Theorem~1.1]{HK13}}]\label{thm:hk}
Every $3$-connected cubic planar graph has a cycle of length $2^k$ for some $2\le k\le 7$.\footnote{Heckman
and Krakovski number their results 1.1, 1.2, \dots\ without the words Theorem and Lemma; we add these
words.}
\end{theorem}

Their proof is long and partly computer-based. It uses the discharging method with fifteen rules, a
classification into $36$ types of the clusters of small faces along a face, and integer programs for
the faces of length $17$ to~$71$~\cite{HK13}. Computer searches give independent evidence for small
graphs: for example, Ducoffe and Dumitru report that the conjecture holds for all graphs with at most
$40$ vertices and for all cubic graphs with at most $48$ vertices~\cite{DD26}.

This paper describes a formal proof, in Lean~4~\cite{dMU21} with Mathlib~\cite{mathlib20}, of the
conjecture for all cubic planar graphs.

\begin{theorem}\label{thm:main}
Every finite nonempty cubic planar graph has a cycle of length $2^k$ for some $k\ge 2$.
\end{theorem}

The formal statement (Section~\ref{sec:statements}) uses the graph theory of Mathlib and a
combinatorial definition of planarity by rotation systems. The general conjecture stays open, and our
proof is specific to cubic planar graphs. Heckman and Krakovski remark that replacing
$3$-connectivity by $2$-connectivity looks more promising than weakening planarity, because their
proof uses $3$-connectivity only in a few places~\cite[Section~6]{HK13}.

A recent preprint by Rehwaldt~\cite{Reh26} claims a stronger statement, a cycle of length $4$, $8$,
$16$ or~$32$ in every finite nonempty cubic planar graph, with a Lean development. By the author's
own account, several steps, among them the reduction to the $3$-connected case and the completeness
of the finite searches, are argued outside Lean, and the top theorem of the development does not
state the conjecture for an arbitrary graph. Our proof neither confirms nor refutes the bound~$32$.
To our knowledge (literature search of 17 December 2026), the proof described here is the first
proof of Theorem~\ref{thm:main} that a proof assistant checks from the definition of a planar graph
to the statement.

The contributions are the following.
\begin{itemize}
\item A formal proof of Theorem~\ref{thm:main} that depends only on the standard axioms of Lean. The
  statement is in a short file that a reader can compare with the informal statement
  (Section~\ref{sec:statements}).
\item A formalization of the method of Heckman and Krakovski for an abstract interface
  (Section~\ref{sec:interface}). Theorem~\ref{thm:hk} is proved in its original form, with vertex
  connectivity, and also with $3$-edge-connectivity.
\item At faces of length~$17$, the printed argument of~\cite[Section~5, pp.~37--41]{HK13} does not close, in
  our reading. We close this case with certificates that programs generate and the Lean kernel checks
  (Section~\ref{sec:face17}). So the formal proof confirms Theorem~\ref{thm:hk}, with the same bound
  $k\le 7$. Some other steps of the printed argument, among them steps at face lengths $9$, $10$,
  $11$, $18$ and~$19$, are incomplete as printed; the formal proof takes other routes there, and our
  notes in the repository list all these places (\file{notes/HK_GAPS.md}).
\item The extension from $3$-connected to all cubic planar graphs, by a decomposition and the
  necklace construction (Section~\ref{sec:caseB}).
\end{itemize}

This paper is a guide to the formal proof, not a transcription of it: we explain the ideas and give
the Lean files where the details are. The proof is in the public repository
\url{https://github.com/jklaise/erdos-gyarfas-cubic-planar}, and this paper describes its commit
\texttt{1560f08}.\footnote{Full commit hash: \texttt{1560f08846fc8ac50fe9877300b42195580e3dc6}.} An
archive of the repository is at \url{https://doi.org/10.5281/zenodo.25327729}.
Paths are relative to the root of the repository, and \file{Planar/} abbreviates
\file{Erdos64/Planar/}.

\begin{remark}\label{rem:u7}
The proof gives more than Theorem~\ref{thm:main}: it derives a contradiction from the absence of
cycles of lengths $4,8,16,32,64,128$ (Section~\ref{sec:overview}). So every finite nonempty cubic
planar graph has a cycle of length $2^k$ with $2\le k\le 7$, the bound of Theorem~\ref{thm:hk}. The
repository proves this form as \lean{Top.Final.cubic_planar_le_seven}, and the connected case as
\lean{Top.Final.cubic_planar_connected_le_seven} (\file{Planar/Top/FinalU7.lean}).
\end{remark}

\section{Definitions and formal statements}\label{sec:statements}

\subsection{Graphs and cycles}
Graphs are Mathlib's simple graphs \lean{G : SimpleGraph V} on a finite type~\lean{V}. A graph is
cubic if \lean{G.IsRegularOfDegree 3}. A cycle is a closed walk \lean{c : G.Walk v v} with
\lean{c.IsCycle}, and its length is its number of edges. For $3$-edge-connectivity we use Mathlib's
\lean{G.IsEdgeConnected 3}.

\subsection{Planarity}
Mathlib (v4.36.0) has no definition of planar graphs, of embeddings of graphs in surfaces, or of
rotation systems, so we use the combinatorial description of embeddings in the sphere by rotation
systems (\file{Planar/Defs.lean}, Listing~\ref{lst:defs}). A \emph{dart} is an ordered pair
$(u,v)$ of adjacent vertices. A \emph{rotation system} is a permutation of the darts that keeps the
tail of each dart and permutes the darts at each vertex in one cycle. The \emph{face permutation}
sends the dart $(u,v)$ to the image of $(v,u)$ under the rotation, that is, to the dart at~$v$ that
follows $(v,u)$ in the cyclic order at~$v$; the \emph{faces} are its orbits. The darts of a face, in
the order of the face permutation, form a closed walk, the \emph{facial walk} of the face. A connected graph is
\emph{connected planar} if it has no edge or if it has a rotation system with
$|V|+|F|=|E|+2$, where $F$ is the set of faces. A graph is \emph{planar} if each of its connected
components, as an induced subgraph, is connected planar. (Euler's formula is required per component,
because a rotation system acts on each component separately.)

For a connected finite graph with an edge, the existence of such a rotation system is equivalent to
planarity in the usual sense. If the graph is embedded in the sphere, every face is an open disc, the
local rotations at the vertices form a rotation system whose orbits are the faces, and Euler's formula
holds. Conversely, a rotation system with $|V|+|F|=|E|+2$ describes an embedding in a closed
orientable surface of Euler characteristic~$2$, which is the sphere (the Heffter--Edmonds--Ringel
rotation principle and the classification of surfaces~\cite[Sections~3.1, 3.2 and~3.4]{MT01}). This
equivalence is not formalized: it is the place where the formal statement must be compared with the
usual one. For Theorem~\ref{thm:main} to imply the usual statement, only the first direction is
needed, that every graph that is planar in the usual sense satisfies our definition; if the definition
also admitted a graph that is not planar, the theorem would only say more. The formal proof of the
Four Colour Theorem also defines planarity combinatorially, by Euler's formula for
hypermaps~\cite{Gon08}, and Doczkal proved formally that every simple graph with no $K_5$ or
$K_{3,3}$ minor has a plane embedding in this combinatorial sense~\cite{Doc21}.

The proof itself works with the combinatorial definition only. The facts about plane maps that it
needs are proved from the definition, through the cycle space over $\mathbb{F}_2$: Euler's inequality
$|V|+|F|\le|E|+2$ for every rotation system, the separation of the faces by a cycle, the fact that the
two sides of an edge lie in different faces unless the edge is a bridge, the fact that every facial
walk of a bridgeless cubic graph is a cycle, and Lemma~1.3 of~\cite{HK13} (\file{Planar/Map/}).

We also checked the definition itself. As sanity checks, \file{Planar/Controls.lean} proves that the
cube and $K_4$ are planar and that $K_{3,3}$, $K_5$ and the Petersen graph are not. In addition, a
program that decides the definition literally, by trying every rotation system, gives the same
verdict as the planarity test of nauty~\cite{MP14} on all graphs with at most $8$ vertices except
$2{,}789$ dense graphs with too many rotation systems to try, on all connected graphs of maximum
degree~$3$ with at most $11$ vertices, and on all connected cubic graphs with at most $18$ vertices
(\file{checks/planarity/}). This is evidence, not a proof.

\begin{lstlisting}[float=htbp,caption={Planarity (\texttt{Planar/Defs.lean}; doc-strings omitted).},label=lst:defs]
structure RotationSystem where
  rot : Equiv.Perm G.Dart
  fst_rot (d : G.Dart) : (rot d).fst = d.fst
  sameCycle_of_fst_eq (d d' : G.Dart) : d.fst = d'.fst → rot.SameCycle d d'

def RotationSystem.facePerm (ρ : RotationSystem G) : Equiv.Perm G.Dart :=
  (Function.Involutive.toPerm _ Dart.symm_involutive).trans ρ.rot

noncomputable def RotationSystem.numFaces (ρ : RotationSystem G) : ℕ :=
  Nat.card (Quotient (Equiv.Perm.SameCycle.setoid ρ.facePerm))

def IsConnectedPlanar : Prop :=
  G.Connected ∧
    (G.edgeSet = ∅ ∨
      ∃ ρ : RotationSystem G, Nat.card V + ρ.numFaces = Nat.card G.edgeSet + 2)

def IsPlanar : Prop :=
  ∀ C : G.ConnectedComponent, IsConnectedPlanar (G.induce C.supp)
\end{lstlisting}

\subsection{Connectivity}
The file \file{Planar/ThreeConnected.lean} defines vertex $3$-connectivity,
\lean{IsThreeConnected} (Listing~\ref{lst:conn}): the graph has at least four vertices, and for any
vertices $a$ and~$b$, any two vertices other than $a$ and~$b$ are joined by a walk that avoids $a$
and~$b$. For cubic graphs it
implies Mathlib's $3$-edge-connectivity. The development also proves the converse walk property for
cubic $3$-edge-connected graphs (\file{Planar/Connectivity.lean}), but it does not state the
equivalence of the two notions as one theorem.

\begin{lstlisting}[float=htbp,caption={Vertex $3$-connectivity (\texttt{Planar/ThreeConnected.lean}).},
label=lst:conn]
def IsThreeConnected [Fintype V] (G : SimpleGraph V) : Prop :=
  4 ≤ Fintype.card V ∧ ∀ a b u v : V, u ≠ a → u ≠ b → v ≠ a → v ≠ b →
    ∃ p : G.Walk u v, ∀ z ∈ p.support, z ≠ a ∧ z ≠ b

theorem isEdgeConnected_three_of_isThreeConnected [Fintype V] {G : SimpleGraph V}
    [DecidableRel G.Adj] (hreg : G.IsRegularOfDegree 3) (h3 : IsThreeConnected G) :
    G.IsEdgeConnected 3
\end{lstlisting}

\subsection{The theorems}
Listing~\ref{lst:main} gives the statements of Theorem~\ref{thm:main}, for connected graphs and for
all graphs; Listing~\ref{lst:hk} gives Theorem~\ref{thm:hk} in the vertex and edge forms; Table~\ref{tab:thms}
gives the full names and files. The hypothesis \lean{Nonempty V} is necessary, because the graph on
the empty type is cubic and planar and has no cycle (\file{Planar/Controls.lean}). The file
\file{ChallengePlanar.lean} has the two statements of Listing~\ref{lst:main} with \lean{sorry} in
place of the proofs; with \file{Planar/Defs.lean} (81 lines) and the definitions of Mathlib, it is
all that a reader has to check to know what is proved.

\begin{lstlisting}[float=htbp,caption={Theorem~\ref{thm:main} (\texttt{SolutionPlanar.lean}; the same
statements are in \texttt{ChallengePlanar.lean}). Here \texttt{V : Type*} and
\texttt{G : SimpleGraph V}.},label=lst:main]
theorem cubic_planar_connected [Fintype V] [DecidableRel G.Adj]
    (hreg : G.IsRegularOfDegree 3) (hplanar : IsConnectedPlanar G) :
    ∃ (k : ℕ) (v : V) (c : G.Walk v v), k ≥ 2 ∧ c.IsCycle ∧ c.length = 2 ^ k

theorem cubic_planar [Fintype V] [Nonempty V] [DecidableRel G.Adj]
    (hreg : G.IsRegularOfDegree 3) (hplanar : IsPlanar G) :
    ∃ (k : ℕ) (v : V) (c : G.Walk v v), k ≥ 2 ∧ c.IsCycle ∧ c.length = 2 ^ k
\end{lstlisting}

\begin{lstlisting}[float=htbp,caption={Theorem~\ref{thm:hk}, vertex and edge forms (Table~\ref{tab:thms}).},label=lst:hk]
theorem heckman_krakovski_vertex [Fintype V] [DecidableRel G.Adj]
    (hreg : G.IsRegularOfDegree 3) (hplanar : IsConnectedPlanar G)
    (h3 : IsThreeConnected G) :
    ∃ (k : ℕ) (v : V) (c : G.Walk v v), 2 ≤ k ∧ k ≤ 7 ∧ c.IsCycle ∧ c.length = 2 ^ k

theorem heckman_krakovski [Fintype V] [DecidableRel G.Adj]
    (hreg : G.IsRegularOfDegree 3) (hplanar : IsConnectedPlanar G)
    (h3 : G.IsEdgeConnected 3) :
    ∃ (k : ℕ) (v : V) (c : G.Walk v v), 2 ≤ k ∧ k ≤ 7 ∧ c.IsCycle ∧ c.length = 2 ^ k
\end{lstlisting}

\begin{table}[htbp]
\footnotesize
\caption{The main theorems. All Lean names start with \texttt{Erdos64.Planar.}}\label{tab:thms}
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Lean name & File \\
\midrule
Theorem~\ref{thm:main} & \lean{cubic_planar} & \file{SolutionPlanar.lean} \\
Theorem~\ref{thm:main}, connected & \lean{cubic_planar_connected} & \file{SolutionPlanar.lean} \\
Theorem~\ref{thm:hk} & \lean{Top.Final.heckman_krakovski_vertex} & \file{Planar/Top/FinalHKVertex.lean} \\
Theorem~\ref{thm:hk}, edge form & \lean{Top.Final.heckman_krakovski} & \file{Planar/Top/FinalCore.lean} \\
The core (Listing~\ref{lst:core}) & \lean{Top.Final.hkCore} & \file{Planar/Top/FinalCore.lean} \\
Remark~\ref{rem:u7} & \lean{Top.Final.cubic_planar_le_seven} & \file{Planar/Top/FinalU7.lean} \\
\bottomrule
\end{tabular}
\end{table}

\section{The proof}\label{sec:proof}

\subsection{Overview}\label{sec:overview}
Let $\Useven=\{4,8,16,32,64,128\}$. Let $G$ be a connected cubic planar graph with no cycle of
length $2^k$, $k\ge 2$. Then $G$ has no cycle with length in~$\Useven$, and the proof derives a
contradiction in two steps (\file{Planar/Top/Main.lean}, \file{Planar/Top/Final.lean}).
\begin{enumerate}
\item From $G$ we obtain a graph that satisfies an interface \lean{HK.HKData}
  (Section~\ref{sec:interface}): $G$ itself if it is $3$-edge-connected (Case~A), and otherwise a
  necklace built from a piece of~$G$ (Case~B, Section~\ref{sec:caseB}).
\item No graph satisfies the interface (\lean{hkCore}, Listing~\ref{lst:core}). This is the method of
  Heckman and Krakovski (Sections~\ref{sec:core} and~\ref{sec:face17}).
\end{enumerate}
A graph that is not connected is treated component by component, since every component of a cubic
planar graph is a connected cubic planar graph (\lean{Controls.connected_implies_planar}).

\begin{lstlisting}[float=htbp,caption={The core (\texttt{Planar/Top/Main.lean}, \texttt{Planar/Top/FinalCore.lean}).},label=lst:core]
def HKCoreStatement : Prop :=
  ∀ (V : Type u) [Fintype V] [DecidableEq V] (G : SimpleGraph V) [DecidableRel G.Adj],
    HK.HKData G → False

theorem hkCore : HKCoreStatement.{u}
\end{lstlisting}

\subsection{The interface}\label{sec:interface}
In our reading, the proof of~\cite{HK13} uses $3$-connectivity in two ways: through their Lemma~1.3
(in the form that we use: two different faces with two common vertices $x\ne y$ share the edge $xy$;
the lemma also says that the two faces have no other common vertex), and through steps of the
form ``then $\{a,b\}$ is a vertex cut of size~$2$ (or $a$ is a cut vertex), a contradiction''.
We keep weakened forms of exactly these two properties in a list of conditions, which we call the
\emph{interface} (\lean{HK.HKData}, \file{Planar/HK/Interface.lean}). A graph satisfies the
interface if it is cubic and connected, and if it has a rotation system that satisfies Euler's
formula and in which every facial walk is a cycle, together with the following data and properties:
\begin{itemize}
\item a set of at most two \emph{exceptional} faces, each of length at least~$129$, such that
  Lemma~1.3 holds for every pair of faces that are not both exceptional;
\item a partition of the vertex set into \emph{sheets}, such that the vertices of each
  non-exceptional face are in one sheet, and two vertices of one sheet are not separated by any two
  other vertices;
\item no cut vertex, and each vertex of a vertex cut of size~$2$ lies on two different exceptional
  faces (so the graph then has two exceptional faces, and the vertex lies on both);
\item no cycle with length in~$\Useven$.
\end{itemize}
The core of the proof uses only these properties of the graph.

\emph{Case A} (\file{Planar/Top/CaseA.lean}). A $3$-edge-connected cubic planar graph with no cycle
with length in $\Useven$ satisfies the interface with no exceptional face and one sheet. Its facial
walks are cycles and Lemma~1.3 holds, by the facts on plane maps of Section~\ref{sec:statements}.
The connectivity properties follow from $3$-edge-connectivity (\file{Planar/Connectivity.lean}).

\subsection{Case B: the decomposition and the necklace}\label{sec:caseB}

\emph{Decomposition} (\file{Planar/Decomp/Main.lean},
\lean{exists_threeEdgeConnected_piece}). A connected cubic planar graph $G$ that is not
$3$-edge-connected contains a $3$-edge-connected cubic planar graph $R$ with an edge $st$, in the
following sense: there is an injective map $\varphi\colon V(R)\to V(G)$ that sends the edges of
$R-st$ to edges of~$G$. Call a vertex set $A$ a \emph{split} if exactly two edges leave $A$ and both
$A$ and its complement induce connected subgraphs. A connected cubic graph that is not
$3$-edge-connected has a split; this includes graphs with a bridge (\file{Planar/Decomp/Cut.lean}).
Let $A$ be a split of minimum size, let $s$ and $t$ be the ends in $A$ of the two edges that leave
$A$, and let $R=G[A]+st$. The minimality of $A$ gives that $R$ is a simple cubic
$3$-edge-connected graph: a defect would give a smaller split (\file{Planar/Decomp/Minimal.lean},
\file{Planar/Decomp/RGraph.lean}). The rotation
system of $G$ gives one of $R$, and Euler's formula for $R$ follows from Euler's formula for~$G$,
Euler's inequality for $R$ and for $G[V\setminus A]$, and a count of faces and darts
(\file{Planar/Decomp/RRot.lean}, \file{Planar/Decomp/Main.lean}).

A cycle of $R-st$ maps to a cycle of $G$ of the same length. So, if $G$ has no cycle with length in
$\Useven$, neither has $R-st$. The graph $R-st$ is not cubic, and the necklace turns it into a cubic
graph without creating short cycles.

\emph{The necklace} (\file{Planar/Necklace/}). Let $R$ be a $3$-edge-connected cubic planar graph,
let $st$ be an edge of~$R$, and let $k=43$. The necklace $N$ has the vertex set
$V(R)\times\mathbb{Z}_k$. For each edge $xy\ne st$ of $R$ and each $i$ it has the edge
$(x,i)(y,i)$, and for each $i$ it has the \emph{connector} $(s,i)(t,i+1)$
(\file{Planar/Necklace/Graph.lean}). So $N$ consists of $k$ copies (\emph{sheets}) of $R-st$, joined
in a ring by the connectors. The graph $N$ is cubic and connected, and the rotation system of~$R$,
with each connector in the place of~$st$, satisfies Euler's formula for~$N$. The faces of $N$ are the
copies of the faces of $R$ other than the two faces $f_1\ne f_2$ at $st$, and two faces that run
through all the sheets, of lengths $k|f_1|$ and $k|f_2|$, both at least $3k=129$
(\file{Planar/Necklace/Faces.lean}). A cycle of $N$ without a connector lies in one sheet and is a
copy of a cycle of $R-st$. A cycle that uses one connector uses all of them, and it has at least three
vertices in each sheet, because $s$ and $t$ are not adjacent in $R-st$; so its length is at least
$3k=129$ (\file{Planar/Necklace/U7.lean}). Hence $N$ has no cycle with length in $\Useven$ if $R-st$
has none; $k=43$ is the smallest $k$ with $3k>128$. The necklace is not $3$-connected, but it
satisfies the interface, with the two long faces as the exceptional faces and the copies of $R-st$ as
the sheets: the pairs of faces that violate Lemma~1.3, and the vertex cuts of size~$2$, all come from the
connectors (\file{Planar/Necklace/Data.lean}, \lean{necklaceData};
\file{Planar/Necklace/Statement.lean}).

\subsection{The core: discharging}\label{sec:core}
Give each vertex the charge $1=4-\deg(v)$ and each face $f$ the charge $4-|f|$. By Euler's formula
and cubicity the total charge is~$8$~\cite[Lemma~5.1]{HK13} (\file{Planar/HK/S5/Charge.lean}). The
fifteen rules of~\cite{HK13} move charge: Rules~1--11 from faces of length $3$ and $5$ to longer faces,
across a common edge or along a ``link'' through a vertex, and Rules~12--15 from each vertex to its
faces. In the formalization every transfer is written on darts, so that every vertex ends with
charge~$0$ and the total stays~$8$ for any amounts (\file{Planar/HK/S5/Rules.lean},
\file{Planar/HK/S5/Tables.lean}). It is therefore enough to prove that every face ends with charge at
most~$0$ (\file{Planar/Top/Core.lean}, \lean{core_of_face_bounds}). Faces have no length in
$\Useven$, because facial walks are cycles. The bounds are proved by face length.
\begin{itemize}
\item Lengths $3$, $5$, $6$, $7$: \cite[Lemma~5.2]{HK13} (\file{Planar/HK/S5/}).
\item Lengths $9$ to $71$. The charge that a face $f$ receives comes from \emph{clusters} along~$f$
  \cite[Section~3]{HK13}: subgraphs formed by faces of lengths $3$, $5$, $6$ and~$9$ that meet $f$
  along a path $P(c)$ of~$f$ (\file{Planar/HK/S3/Cluster.lean}). Heckman and Krakovski classify the
  clusters into $36$ types and bound, for each type, the charge that a cluster sends to~$f$
  \cite[Lemma~5.4]{HK13}. Take a family of clusters whose paths are pairwise disjoint and contain
  every edge of $f$ across which $f$ receives charge. A vertex of $f$ on no path sends at most
  $1/3$ to~$f$, so the final charge of $f$ is at most
  \[
    4-|f|+\sum_{c} \mathrm{ch}_f(c) + \tfrac13\Bigl(|f|-\sum_c |P(c)|\Bigr),
  \]
  where $\mathrm{ch}_f(c)$ is the charge sent by~$c$ and $|P(c)|$ is the number of vertices of
  $P(c)$ (the bookkeeping of~\cite{HK13}; \file{Planar/Top/BrgBridge.lean}).
  With the bounds per type, this becomes an integer program in the numbers of clusters of each
  type. In the formal proof each integer program is a list of
  rows, each row is a theorem, and the kernel checks a certificate for the program: a dual solution
  of the linear relaxation, or a branch-and-bound tree with dual solutions at its leaves
  (\file{Planar/Top/BrgLP.lean}). Many rows rest on statements about pairs of clusters, in the spirit
  of \cite[Lemma~3.4]{HK13}: the paths of two clusters of the family are disjoint, which the capacity
  row needs, and two clusters of certain types have no common vertex off~$f$, which the rows from
  cycles through several clusters need. These statements are proved pair of types by pair of types,
  by generated case analyses (\file{Planar/HK/S3/}, \file{Planar/HK/S4/}).
\item Length at least $72$: \cite[Lemma~5.5]{HK13}, with its inputs from Section~3 of~\cite{HK13}
  (\file{Planar/HK/S5/Large.lean}, \file{Planar/Top/CnsLarge.lean}, \file{Planar/Top/LgiLarge.lean}).
\item Length $17$: Section~\ref{sec:face17}.
\end{itemize}

\subsection{Faces of length 17}\label{sec:face17}

\emph{The printed argument.} Heckman and Krakovski treat the faces of length $17$ and $18$ together
\cite[Section~5, pp.~37--41]{HK13}. The argument is a case analysis whose leaves are integer programs in the
numbers of clusters of each type. A face of length $17$ ends with charge at most~$0$ if the total
charge that it receives is at most $|f|-4=13$. When we formalized this case, we found that the
printed constraints do not give this bound: in nine of the eleven leaves of the case tree, the
printed constraints admit integer points whose total is larger than~$13$, even when every printed
constraint is used and two of them are strengthened as the printed proofs allow
(\file{notes/HK_GAPS.md}, items A1, B16 and B17).
In addition, sixteen of the constraints that this case uses are stated with a short justification
or none (\file{notes/HK_GAPS.md}, item C25). This is a
statement about the printed argument only. The theorem is true: the formal proof confirms
Theorem~\ref{thm:hk}, with the same bound $k\le 7$.

Further constraints that we could prove by local arguments did not close the case either. In our
computations, the configurations that remain could not be excluded by arguments about one cluster
at a time; we exclude them with the whole arrangement of the clusters around the face, and this is
what the certificates do.

\emph{The repair.} The formal proof of the bound at length~$17$ has four parts.
\begin{enumerate}
\item \emph{Points.} At length $17$ the clusters are grouped into \emph{classes}: the types
  of~\cite{HK13}, some of them refined by the lengths of neighbouring faces
  (\file{Planar/Top/T54M17Tab.lean}). Take a family of clusters along a face $f$ of length $17$ as in
  Section~\ref{sec:core}. If the bound there does not already give final charge at most~$0$, then
  the numbers of clusters in the classes form one of $624$ integer points of an integer program;
  this is checked with a branch-and-bound certificate (\file{Planar/Top/T54M17IP.lean},
  \lean{ip17_proved}). Further constraints, proved from the structure of the clusters, reduce these
  to $120$ lists of classes, the \emph{points} (\file{Planar/Top/T54M17RowsAtAb.lean},
  \file{Planar/Top/T54M17Split.lean}, \file{Planar/Top/T54M17Pts.lean}).
\item \emph{Arrangements.} An arrangement for a point records the cyclic order of the clusters
  around~$f$, the orientation of each cluster, the lengths of the gaps between consecutive clusters,
  and a length class for each face that meets $f$ in a gap (\file{Planar/Top/R10FArrReal.lean}).
  Each family whose classes form a point realizes one of the arrangements generated for that point,
  up to mirror symmetry (\file{Planar/Top/ARRCMain2.lean}, \lean{arr17_exists};
  \file{Planar/Top/R10FMir17D2.lean}). The arrangements are listed in certificate trees, which are
  prefix trees over the gap values. Many branches end because a constraint of the arrangement model
  fails, or with a short witness of a contradiction: a run of consecutive faces along $f$ the
  boundary of whose union is a cycle with length in~$\Useven$; disjoint detours through faces and
  clusters along $f$ that turn $f$ into a cycle of length $32$ or $64$; or a pattern of faces that
  would extend a cluster of the family, against its maximality (\file{Planar/Top/R10FCert17b.lean},
  \file{Planar/Top/R10FCert17c.lean}; data in \file{Planar/Top/R10FC17c/},
  \file{Planar/Top/R10FC17d/}, \file{Planar/Top/R10FChk17/} and \file{Planar/Top/R10FOrd17/};
  soundness in \file{Planar/Top/R10FWalk17A2.lean} to \file{Planar/Top/R10FWalk17D.lean} and
  \file{Planar/Top/R10FWalkS17.lean}).
\item \emph{Local models.} The remaining branches give $64{,}038$ leaves, in $3{,}433$
  lists of $437$ data modules (\file{Planar/Top/R10FObl17.lean}, \lean{PhObl17}). The leaves are
  closed with \emph{local models}. A local model is a small configuration of faces with labelled
  vertices, built from a window of the arrangement. A certificate tree for the model goes through the
  ways in which labels can be identified and chords added, and every branch ends with a
  contradiction: a cycle with length in~$\Useven$, a vertex with four distinct neighbours, or a
  violated condition on the faces (\file{Planar/L9/LcCert.lean}). For $47{,}730$ leaves one local
  model is refuted in this way (\file{Planar/Top/RP27PlaceT4.lean}, \lean{closed_runlT4}). For the
  other $16{,}308$ leaves, a detour witness as in~(2) is completed with the non-adjacency of one to
  three pairs of faces along~$f$, which local models certify (\lean{pairNA_of_modelT4} in
  \file{Planar/Top/RP27PlaceT4.lean}; \lean{R10F.Max9.closed_fam2_35} in
  \file{Planar/Top/MX9Fam35P.lean}).
  One soundness theorem covers all models
  (\file{Planar/L9/LcSoundT4P.lean}, \lean{lcSoundT4}), together with a theorem that a family of
  clusters that realizes an arrangement also realizes the local models built from it
  (\file{Planar/L9/LmBuildMain.lean}, \lean{lmReal_of_realises}). The models are in
  \file{Planar/L9/P/}.
\item \emph{Leaf proofs.} Generated modules prove each leaf from its local models and prove the
  obligations of each data module (\file{Planar/Top/PLT17b/}). They are assembled in
  \file{Planar/Top/FinalPh17.lean} (\lean{phObl17_proved}), which gives the bound at length~$17$
  through \file{Planar/Top/R10FFinal17.lean} and \file{Planar/Top/RP27Eng17.lean}.
\end{enumerate}

\emph{Relation to the printed proof elsewhere.} Away from face length $17$, the formal proof follows
the method of~\cite{HK13}: the same charges and rules (Rule~4(b) is made total, and Rules~8 and~11
are read per link route, \file{Planar/HK/S5/Tables.lean}; an auxiliary rule for faces of length~$10$
is proved to send nothing, \file{Planar/Top/R10FTen.lean}), the clusters and their types, and the
bounds by face length. It is not a line-by-line transcription. Many steps that~\cite{HK13} state briefly or
leave to the reader are proved by generated case analyses, and at several places the formal proof
takes a different route from the printed one; for example, for faces of length at least $72$, one
pair of cluster types is handled with a modified family of clusters (\file{Planar/Top/CnsLarge.lean}).
We do not discuss these places here. Our notes on the places where the printed argument is
incomplete, with the route that the formal proof takes at each of them, are published with the
repository (\file{notes/HK_GAPS.md}).

\section{The formalization}\label{sec:formal}

\subsection{Scale}
The proof uses Lean~4 v4.36.0 and Mathlib v4.36.0. It has about $20{,}100$ modules and
$3.5$~GB of Lean source, most of it generated data: certificates, local models and leaf proofs
(Table~\ref{tab:scale}). Three generated model files have more than $10{,}000$ lines. Checking the
proof takes about $225$ CPU hours: a build of the repository from its sources, with $8$ parallel jobs
on a laptop with an Apple M3 Max processor, took $27$ hours and at most about $22$~GB of memory.

\begin{table}[htbp]
\small
\caption{Modules and size of the Lean source by directory (2026-12-17).}\label{tab:scale}
\begin{tabular}{@{}lrrp{0.5\textwidth}@{}}
\toprule
Directory & Modules & Size & Content \\
\midrule
\file{Planar/Map/} & 5 & 0.06 MB & plane maps from Euler's formula \\
\file{Planar/Decomp/} & 7 & 0.1 MB & the decomposition (Case B) \\
\file{Planar/Necklace/} & 10 & 0.1 MB & the necklace (Case B) \\
\file{Planar/HK/} & 12{,}018 & 2.0 GB & Sections 2--5 of \cite{HK13}, with generated case analyses \\
\file{Planar/L9/} & 3{,}815 & 1.3 GB & local models for faces of length 17 \\
\file{Planar/Top/} & 4{,}215 & 95 MB & face bounds, certificates for length 17, assembly \\
other & 30 & 0.4 MB & definitions, controls, connectivity, root files \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Trust}
The theorems of Table~\ref{tab:thms} depend only on the axioms \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound}, as reported by \lean{#print axioms}. Small test
modules showed that \lean{#print axioms} also reports the axioms of proofs in imported modules,
through public and non-public imports, so its output covers the whole import closure. In particular
the output contains no \lean{sorryAx}, so no proof in the import closure uses \lean{sorry}
(\file{ChallengePlanar.lean} uses \lean{sorry} by design, and the proof does not import it). No
proof uses \lean{native_decide}, which would make the proof depend on the Lean compiler through the
axiom \lean{Lean.ofReduceBool}. A text search of all Lean source files of the repository
(17 December 2026) found no axiom declaration and no option or attribute that bypasses the kernel,
such as \lean{skipKernelTC}, \lean{debug} options, \lean{implemented_by}, \lean{extern} or
\lean{unsafe}. The certificates are
checked by \lean{decide +kernel}, which evaluates the checking function in the kernel itself. So the
trusted base is the Lean kernel, the statement (\file{ChallengePlanar.lean} with
\file{Planar/Defs.lean}) and the Mathlib definitions that it uses. The programs that generated the
data are not part of the trusted base: the kernel checks their output. They are published with the
repository, so that the data can be generated again (\file{generators/}, with a README that maps each folder
of generated Lean files to its program).

\subsection{Certificates, not searches}
A first attempt to replay the search programs inside the kernel was too slow and used too much
memory. The kernel checks by term reduction, and in our measurements on four small models the same
checking code ran two to three orders of magnitude faster in Lean's interpreter than in the kernel.
We therefore changed
the programs so that they write certificates: trees whose leaves carry short witnesses of a
contradiction, as in Section~\ref{sec:face17}. The kernel checks the certificates, not the search.

\subsection{Development}
From an early stage of the development, a top-level theorem compiled. It was conditional on named
propositions for the parts that were not yet proved, never on \lean{sorry} or on new axioms, and
these propositions were then proved one at a time. The final files compose the steps
(\file{Planar/Top/FinalCore.lean}, \file{Planar/Top/FinalTop.lean}).

\subsection{Comparator files}
The repository has the files for the comparator of Lean, the command \texttt{lake comparator} of
Lake (part of Lean since v4.35.0~\cite{Lean435}): \file{ChallengePlanar.lean} (the statements, with
\lean{sorry}), \file{SolutionPlanar.lean} (the same statements with the same names, with proofs)
and \file{comparator.json}, which names the two modules, the two theorems and the three permitted
axioms. For each named theorem, the comparator checks that the solution states it exactly as the
challenge does, that its proof uses no axiom outside the permitted list, and that the Lean kernel
accepts the proof; it builds and exports the project in a sandbox, and with the option
\texttt{--paranoid} it also runs the other kernels that are bundled with Lean~\cite{LakeComparator}.
These guarantees assume that the files that the challenge imports (here \file{Planar/Defs.lean} and
Mathlib) and the Lake configuration with its dependencies are trusted~\cite{LakeComparator,Comparator}.
With Lean v4.36.0 the sandbox needs \texttt{bubblewrap}, so the command runs on Linux.

\section{Use of AI}\label{sec:ai}
The author used Anthropic's Claude (mainly Claude Opus 5.5, through Claude Code with several
cooperating agents) for most of the work: the analysis of the printed proof of Heckman and
Krakovski, the design of the proof and of the certificates, the Lean code, the generation of the
data, and the first draft of this paper. The author chose the problem, directed the agents, and
decided the approach and the checks. The correctness of the theorems does not rest on trust in the
AI: the Lean kernel checks every proof, and the statements are in \file{ChallengePlanar.lean} and
\file{Planar/Defs.lean}, which a reader can compare with the usual definitions. The author takes full
responsibility for the mathematical claims, proofs, code, paper content and references.

\section{Conclusion and open questions}\label{sec:conclusion}

We have described a formal proof of the Erd\H{o}s--Gy\'arf\'as conjecture for cubic planar graphs,
which extends the theorem of Heckman and Krakovski from $3$-connected to all cubic planar graphs,
and a formal proof of their theorem. Some questions remain.
\begin{enumerate}
\item The conjecture is open in general. The method of~\cite{HK13}, and ours, use cubicity
  throughout; planar graphs of minimum degree~$3$ that are not cubic are not covered.
\item Can the bound $k\le 7$ of Theorem~\ref{thm:hk} be lowered?
\item The certificates prove the case of faces of length~$17$, but they do not explain it. A short
  argument for this case, readable by a person, would be welcome.
\item The proof is large, mostly because of generated data. Smaller certificates would make
  independent checking cheaper.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}